\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},
colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={Learning with visible randomness},
pdfsubject={Feedback, seed budgets and minimax regression}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Bern}{\operatorname{Bern}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\kl}{\operatorname{kl}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Unif}{\operatorname{Unif}}

\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}

\newcommand{\sa}{\mathrm{stat}}
\newcommand{\fb}{\mathrm{fb}}
\newcommand{\mem}{\mathrm{mem}}
\newcommand{\clip}{\operatorname{clip}}
\newcommand{\cH}{\mathcal H}

\newcommand{\unit}{[1/4,3/4]}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries Learning with visible randomness\par}
\vspace{.45em}
{\large How feedback changes the value of a sampling seed\par}
\vspace{.55em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par
\vspace{.25em}
{\small 1 January 2027}
\end{center}

\begin{abstract}
A simulator answers binary queries by comparing independent uniform thresholds to an unknown regression function. The learner also observes $B$ fair bits fixed before sampling. We price the coupling between these bits and the thresholds under an exact constraint on the joint law of \emph{all} answers. For $s$-Hölder regression on $[0,1]^d$, $0<s\le1$, the fastest possible integrated squared risk is of order $N^{-2s/(d+s)}$. Achieving it with a fixed coupling requires order $N$ bits. With feedback, order $N^{d/(d+s)}$ bits are necessary and sufficient. We give matching rates at every intermediate budget. For one unknown probability the respective risks have orders $1/[N(1+\min\{N,B\})]$ and $\max\{N^{-2},4^{-B}/N\}$. At logarithmic budgets the latter endpoint needs order $\log\log N$ rounds if only public history persists. Two rounds suffice with private memory. We test a multiscale implementation against a Bayes decoder on identical answers and measure the smaller effect of seed access in a byte prediction study. The results require a cooperative sampling procedure. They imply no improvement from an unrelated random seed.
We also give the exact static comparison for unrestricted Gaussian location and extend the regression rates to derivative-based H\"older classes by updating local polynomials.
\end{abstract}
\section{What counts as a training example?}
Suppose two learners receive the very same file of independent labels. One also sees a short sequence of fair coins drawn before the first query. The coins are independent of the target. Can this change the learning exponent?

For a familiar extreme, take $n$ answers $Y_i=\ind\{U_i<p\}$ with independent uniform $U_i$. The sample mean has squared risk $p(1-p)/n$. With all thresholds visible the largest successful and smallest unsuccessful thresholds bracket $p$ to order $1/n$ in root mean square. The question is how far one can move between these experiments with a small amount of information about the sampling process. A seed that reproduces a whole array of independent continuous variables exactly would require unbounded precision. Here private randomness supplies all remaining entropy.

The distinction we study is \emph{when a seed's use is determined}. In one protocol a fixed sketch describes the random design before the first response. In another, decisions known to both parties determine what later bits will describe. Neither party gets to set the threshold to a desired test point. Every fresh block of thresholds, averaged over its fresh random bits, is exactly a product of uniform laws even given the earlier history. The replies alone have exactly the ordinary independent law. In particular, no statistic of the label file alone distinguishes the two protocols at a fixed target.

\smallhead{A concrete separation.}
For a Lipschitz function of one variable, take $N$ labels and $\lfloor\sqrt N\rfloor$ fair bits. The optimal integrated squared risks are
\[
 \underbrace{N^{-2/3}}_{\text{labels alone}},\qquad
 \underbrace{N^{-3/4}}_{\text{fixed coupling}},\qquad
 \underbrace{N^{-1}}_{\text{feedback}}
\]
up to constants. The last order equals what one obtains by revealing the entire random design. One useful bit operation is to describe a random count \emph{modulo a small integer}. The count need never be displayed. Its value modulo that integer, together with the observed count of successes, can resolve a local correction. Spatial smoothness lets many sites inherit good estimates from a common parent.

\subsection{Experiment and resources}
Fix $d\ge1$, $0<s\le1$ and $L_0>0$. Let $\cH_s$ be the functions $p$ on $[0,1]^d$ taking values in $I=\unit$ with
$|p(x)-p(y)|\le L_0\|x-y\|_\infty^s$. A designer chooses $N$ locations $x_i$ before observations. Repetitions are allowed. The simulator's sole target-dependent operation is
\[
       Y_i=\ind\{U_i<p(x_i)\}.
\]
The rule for choosing uniforms cannot read a probability or a derivative. It may be arbitrarily expensive. The learner knows the protocol, locations, ordered replies and a uniform string $S$ of $B$ independent fair bits. The string and all private random tapes are sampled independently of the target and of each other. Bounds concern information and number of comparisons. They exclude numerical precision, private randomness and local runtime. All exact-law statements use real arithmetic.

\begin{description}
\item[Static.] Fix the joint law of $(S,U^N)$ independently of $p$, with the uniform string marginal and $U^N\sim\Unif[0,1]^{\otimes N}$.
\item[Public feedback.] Partition queries and bits into successive blocks. The next joint law of the fresh chunk and the new thresholds may depend only on earlier replies and consumed chunks. At each history the two marginals must be uniform bits and product-uniform thresholds, respectively. Condition on the chunk to generate the thresholds with fresh private randomness. Discard private state at the block boundary.
\item[Private memory.] Also permit the choice of the next coupling to use past private state. Require the same two marginal laws conditional even on that state.
\end{description}
We take the block sizes and bit allocations to be deterministic. The complete string is available to the learner for inference. Only previously consumed chunks may help select the next coupling. No future bits are used early. An empty chunk is allowed. One block is static. For a fixed function induction gives independent uniform thresholds over the whole run and independent $\Bern(p(x_i))$ labels. Conditional on the \emph{entire} seed the labels can be dependent. Requiring the product law conditional on that seed would erase the benefit.

Write $R_{\cal A}(N,B)$ for the infimum over designs, protocols of type $\cal A$ and estimators of
\[
       \sup_{p\in\cH_s}\E_p\int_{[0,1]^d}(\widehat p(x)-p(x))^2\,dx.
\]
Write $\rho_{\cal A}(n,b)$ for the analogous risk for a single scalar $p\in I$. Projection onto $I$ never hurts. The regression results also hold up to factors for expected excess binary log loss, since $\kl(p\|q)\asymp(p-q)^2$ on $I$. All constants in regression may depend on $s,d,L_0$. We use natural logarithms for information unless a base is shown. Let $a\vee b=\max(a,b)$ and $a\wedge b=\min(a,b)$.

\subsection{The results}
\begin{theorem}[Learning a function]\label{th:main}
Put $k_0=N^{d/(2s+d)}$ and $k_1=N^{d/(s+d)}$. Define
\[
 k_{\sa}=k_0\vee\left[k_1\wedge (NB)^{d/(2s+2d)}\right],\qquad
 k_{\fb}=k_0\vee(k_1\wedge B).
\]
Uniformly over integers $N\ge1,B\ge0$,
\[
 R_{\sa}(N,B)\asymp k_{\sa}^{-2s/d},\qquad
 R_{\fb}(N,B)\asymp R_{\mem}(N,B)\asymp k_{\fb}^{-2s/d}.
\]
\end{theorem}
The quantity $k$ counts cells at a useful resolution. Both protocols first improve the order when $B$ outgrows $k_0$. Their costs then diverge. Feedback attains the endpoint at $k_1$ bits up to constants. Static sampling needs order $N$ even if the bits jointly describe \emph{all} sites and the learner uses an arbitrary nonlinear procedure.
\begin{theorem}[Learning a number]\label{th:scalar}
For $n\ge1,b\ge0$,
\[
 \rho_{\sa}(n,b)\asymp \frac1{n(1+\min(b,n))},\qquad
 \rho_{\fb}(n,b)\asymp \rho_{\mem}(n,b)
       \asymp n^{-2}\vee(4^{-b}/n).
\]
Public feedback achieves this order in at most $\lceil\log_2\log n\rceil+O(1)$ blocks for large $n$. Private memory needs at most two.
\end{theorem}
\begin{theorem}[Rounds with public history]\label{th:round}
Every $t$-block public feedback protocol, $t\ge1$, has worst-case scalar risk at least
\[
 \frac{c}{n^2}\max\left\{1,\frac{n^{2^{1-t}}}{(1+b)^{2-2^{1-t}}}\right\}
\]
for a universal $c>0$. With $b=O((\log n)^a)$ for any fixed $a>0$, attaining $O(n^{-2})$ requires $t\ge\log_2\log n-\log_2\log\log n-O_a(1)$.
\end{theorem}
The last bound isolates the public memory restriction. The private pilot in Section~\ref{sec:private} changes that restriction.

\smallhead{Which bits remain for localization?}
Combining the three lower bounds is essential. At $b=0$, two blocks cannot have risk of order $n^{-3/2}$. The answers alone are iid and the all-round bit floor is $1/n$ up to constants. The companion supplement \emph{Visible randomness with a growing number of rounds} gives a separate proof of the following proposed refinement under deterministic allocation. Put
\[
 \beta=1-2^{-t},\quad b_0=(\beta-1/2)\log_2 n,\qquad m_*=1+(b-b_0)_+ .
\]
Its squared-error expression is
\[
 n^{-2}\vee (4^{-b}/n)\vee (n m_*)^{-2\beta}.
\]
At $t=2$ the transition is at $\frac14\log_2 n$ bits. Beyond it the incremental budget $m_*$ sets the scale in the last term. A localized rank has a random offset from thresholds below the interval. Counting only the thresholds inside it omits this cost. The supplement treats exceptional offsets and unequal blocks, and contains the fixed-depth predecessor with its conditional count simulator. The results below have independent proofs.

\smallhead{A static comparison with additive noise.}
The statistic that perturbs a Bernoulli count is the empirical process at the unknown $p$. In a Gaussian location experiment one can identify the relevant noise statistic before observing any data. The distinction persists with exactly fair bits. Noise descriptions with a helper and output-constrained quantization are existing subjects~\cite{helper,saldi}.

\begin{proposition}[Gaussian location with a fair seed]\label{prop:normal}
Let $Y_i=\theta+Z_i$ for $\theta\in\mathbb R$, $Z^n\sim N(0,I_n)$ and $n\ge2$. Optimize both a parameter-independent coupling of $Z^n$ and a uniform $b$-bit string $S$ and the decoder of $(Y^n,S)$. Put $M=2^b$, $G\sim N(0,1)$ and $D_M=\inf_{a_1,\ldots,a_M}\E\min_i(G-a_i)^2$. The static minimax squared error is $D_M/n\asymp 4^{-b}/n$.
\end{proposition}
\begin{proof}
Use $G=\sqrt n\,\bar Z$ and
$J=\lfloor M\Phi((Z_1-Z_2)/\sqrt2)\rfloor$, with $\Phi$ the standard normal cdf. This index is uniform, independent of $G$ and computable from the observations without knowing $\theta$. Add $J$ modulo $M$ to the index of a nearest reproduction value for $G$. The resulting seed is uniform even when quantizer cells have unequal probability. Given a preassigned seed, draw $G$ first, infer $J$, draw the normal contrast in its quantile cell and complete the orthonormal coordinates with independent normals. The learner subtracts $J$ modulo $M$ and subtracts the reproduced mean noise from $\bar Y$. Take the infimum over codebooks.

For a converse give $\mu=\sqrt n\,\theta$ a uniform prior on $[-T,T]$. Write $y=\sqrt n\,\bar Y=\mu+G$. The residual coordinates are independent of $G,\mu$ before revealing $S$. At each fixed residual vector and $|y|\le T-A$ the decoder has at most $M$ candidate values for $y-\widehat\mu$. Randomized decoding cannot improve Bayes risk. Integrating the joint density $(2T)^{-1}\varphi(g)\ind\{|y-g|\le T\}$ over this range and $|g|\le A$ lower bounds the scaled Bayes risk by
\[
 (1-A/T)\inf_{a_1,\ldots,a_M}\int_{-A}^A \min_i(g-a_i)^2\varphi(g)\,dg .
\]
Clipping these candidates to $[-A,A]$ only helps in the integral. Their omitted tail cost is at most $4\E[G^2\ind\{|G|>A\}]$. Let $T$ and then $A$ tend to infinity.

Finally, on $[-1,1]$ the density is bounded below and each interval of length $l$ incurs unweighted distortion at least $l^3/12$. Summing over the Voronoi intervals gives $\Omega(M^{-2})$. Partition $g/(1+|g|)$ into $M$ equal cells on $[-1,1]$ and reconstruct at the cell endpoint nearer zero, using zero for a cell crossing zero. Absolute error is at most $2(1+|g|)^2/M$. The fourth moment is finite.
\end{proof}
The real line and the observable residual matter in this equality. It is a scalar quantization constant, with no assertion of equality to the Gaussian Shannon bound. The comparison does not address a lone Gaussian observation without the residual.

\smallhead{Proof map.}
Section~\ref{sec:info} isolates the information paid in one unknown interval. Section~\ref{sec:reg} proves the function rates, using the scalar static construction of Section~\ref{sec:static}. Sections~\ref{sec:round}--\ref{sec:private} establish the scalar results. Section~\ref{sec:exp} separates numerical performance from existence proofs.

\section{What a fixed seed can describe}\label{sec:info}
\begin{lemma}[One interval out of many]\label{lem:split}
At a fixed history consider a block with $b$ fresh bits and product-uniform thresholds. Fix $A$ disjoint intervals. Let $Z$ give every threshold's interval membership, including complementary pieces. Optionally give the within-interval rank permutations as well. Let $V_j$ be the remaining threshold data in interval $j$. Then
\[
            \sum_{j=1}^A I(S;V_j\mid Z)\le b\log 2 .
\]
Suppose a uniform index $J$ selects the only interval whose interior locations can affect the answers. The parameter and $J$ are jointly independent of the block randomness. Replacing the seed by an independent draw from its conditional law given $Z$ changes the joint law of the parameter, $J,Z$, seed and answers by at most $\sqrt{b\log 2/(2A)}$ in total variation.
\end{lemma}
\begin{proof}
Within-bin vectors are independent conditional on $Z$. One may allocate positions to intervals, then independently draw uniform locations inside each interval, separating permutation and sorted values when needed. Thus
$I(S;V_j\mid Z)\le I(S;V_j\mid Z,V_{<j})$.
Sum and apply the chain rule. Comparing $(S,V_J)$ to the conditionally independent pair, the averaged relative entropy is exactly $A^{-1}\sum_j I(S;V_j\mid Z)$. The parameter can be appended with the same kernel in both laws. Apply data processing and Pinsker's inequality.
\end{proof}
Ranks are convenient for a single threshold parameter. They may reveal too much for varying probabilities. The regression argument gives only memberships.

\begin{lemma}[Full observation floor]\label{lem:floor}
For any protocol couple two functions using identical tapes and seed. The probability of a different transcript is at most $\sum_i |p(x_i)-q(x_i)|$.
In the scalar experiment with a uniform prior on $I$, minimum Bayes risk given every tape and all answers equals
\[
        \E\frac{1}{8(M+2)(M+3)}\sim\frac{1}{2n^2},
          \qquad M\sim\Bin(n,1/2).
\]
\end{lemma}
\begin{proof}
Until the first differing answer both procedures use identical thresholds. The first difference requires a threshold on the $p$-run between the two probabilities. Apply the union bound to that run.

For fixed tapes and scalar answers the set of compatible parameters is the interval cut out by the realized comparisons, since the same answers replay the same choices. The posterior is uniform there. The realized threshold vector has the same product law at every $p$, so it is independent of the prior draw after marginalizing the tapes. Of the $M+1$ spacings inside $I$, the parameter selects a size-biased one. Normalized spacings have the Dirichlet law with all parameters one. The expected sum of their cubes is $6/((M+2)(M+3))$ by the beta integral, also for $M=0$. Multiply by $|I|^2/12$ for posterior variance. Binomial concentration gives the equivalent.
\end{proof}

\section{Learning a smooth probability field}\label{sec:reg}
\subsection{Hiding both height and detail}
Take $k=q^d$ equal cubes of side $1/q$. On each cube let $\phi_h$ be the smaller of one and $4q$ times the sup-norm distance to its boundary, set to zero outside. It equals one on a fixed fraction of the cube. For independent fair signs $\theta_h$, use
\[
        p_\theta(x)=a+\delta\sum_{h=1}^k\theta_h\phi_h(x),
        \qquad \delta=\gamma k^{-s/d}.
\]
The signed sum is continuous, bounded by one and Lipschitz with constant at most $8q$, including across faces. Interpolation gives Hölder constant at most $C\gamma$ for the perturbation. Choose $\gamma>0$ small and center $a$ in $[3/8,5/8]$. Error in recovering the sign from the estimated mean on the flat part costs at least $c_d\delta^2/k$ in integrated loss, even given $a$.

Two routes force a constant fraction of sign errors. First, if information about the signs is at most $c k$ for small $c$, mean testing advantage is at most $\sqrt{c/2}$ by Pinsker, Jensen and $\sum_h I(\theta_h;T)\le I(\theta;T)$ for independent signs and data $T$. Second, if cube $h$ receives $N_h$ queries, changing its sign costs at most $2\delta N_h$ in total variation by Lemma~\ref{lem:floor}. Averaging gives at most $2\delta N/k$. With $k\asymp k_1$ and small $\gamma$, testing with the other signs disclosed still has constant error. This proves the full observation floor for every budget. Integer grids throughout can be rounded at a bounded factor.

\smallhead{All feedback protocols.}
For fixed $a$, the ordinary label vector has information at most $C N\delta^2$ about the signs. Compare its conditional product law to the constant-$a$ product and use the quadratic bound for binary divergence on $I$. Adding the seed costs at most $B\log 2$. When $B\le k_1$, take $k$ a sufficiently large constant multiple of $k_0\vee B$ rounded to a $d$th power. Then $N\delta^2\le\gamma^2 k$ and both terms together are small compared with $k$. For $B>k_1$ use the preceding floor.

\smallhead{Static protocols.}
For $B\le N$, choose $k$ of order $k_{\sa}$ rounded up and set $A=\lceil C_1(1+B/k)\rceil$ for a large fixed $C_1$. Divide $[3/8,5/8]$ into $A$ intervals of width $w=1/(4A)$ and choose $a$ as the midpoint of a uniformly selected interval $J$. Then
\[
        B k^{-1-s/d}\lesssim 1,\qquad
        N k^{-2s/d}(1+B/k)\lesssim k .
\]
The first follows from $k\ge(NB)^{d/(2s+2d)}$ and $B\le N$ when $B>0$. The second follows from this lower bound on $k$ and $k\ge k_0$. Taking $\gamma$ sufficiently small after $C_1$ ensures $\delta\le w/4$. Give the learner $J$ and all memberships $Z$. Outside the chosen bin answers are determined. Inside, given $Z,J,\theta$ but before revealing the seed, each comparison is independent with probability within $\delta/w$ of $1/2$. There are $Nw$ such comparisons on average. Hence
\[
 I(\theta;Y^N\mid Z,J)\le C N\delta^2 A,\qquad
 I(\theta;S\mid Y^N,Z,J)
 \le I(\theta,Y^N;S\mid Z,J)\le B\log 2/A .
\]
The last inequality uses Lemma~\ref{lem:split}, since given $Z,J$ only $V_J$ and independent signs determine the replies. The first term is $O(C_1\gamma^2 k)$ and the second at most $k\log 2/C_1$. This proves the static converse. For $B>N$ the full observation floor suffices. The unknown common height is crucial. If announced before fixing the coupling, it would invalidate the averaging over $J$.

\subsection{Static upper bound}
With no bits, use about $k_0$ cells, empirical means from repeated center queries and piecewise constant prediction. Squared bias is $O(k_0^{-2s/d})$ and variance $O(k_0/N)$. For $B\ge k_0$, take $k$ a $d$th power comparable to $k_{\sa}$ rounded down. Allocate $\lfloor N/k\rfloor$ queries and $\lfloor B/k\rfloor$ bits independently at each center. The scalar construction in Section~\ref{sec:static} gives risk at most a constant times
\[
        k^{-2s/d}+\frac{k^2}{N(B\wedge N)} .
\]
This has the required order. Unused queries can be independent and ignored.

\subsection{Feedback without a logarithmic cost per site}
A separate high-precision scalar procedure at every site would spend an extra logarithmic factor. Instead, one coarse estimate initializes many finer sites. Only accuracy relative to the parent matters. We first describe the local operation.

\begin{lemma}[Count correction]\label{lem:anchor}
Suppose both parties have $r\in I$ and $|p-r|\le E$ for some $E>0$. Given $T\ge1$, there is a single block with $m=\lceil D T/E\rceil$ comparisons and $O(T+\log(2+E))$ public bits producing $r'\in I$ such that
\[
      |r'-r|\le E,\qquad
      \Pp\{|r'-p|>E/4\}\le 3e^{-T}.
\]
The movement bound holds even if the premise on $r$ fails. Here $D$ is a universal constant.
\end{lemma}
\begin{proof}
Take $K=\lceil 8mE+2\rceil$. Write $H$ for the number of thresholds below $r$ and $C$ for the number of actual successes. With product-uniform thresholds, $H\sim\Bin(m,r)$ and $C-H$ has the law of a signed $\Bin(m,|p-r|)$. Hence by Bernstein's inequality
\[
  |C-H-m(p-r)|\le mE/4
\]
except with probability at most $2e^{-T}$ for large enough $D$. Generate $H\bmod K$ by inverse CDF using $(S_*+V)/2^b$ for a fresh uniform $b$-bit integer $S_*$ and private $V$ uniform on $[0,1)$. Here $b=\lceil\log_2 K+T/\log 2\rceil$. Draw $H$ conditionally on its residue. Choose the $H$ positions uniformly, draw independent thresholds below $r$ in those positions and above it elsewhere. Conditional sampling followed by marginalization restores exactly the product-uniform law.

The learner uses the same inverse CDF with $V=1/2$. At most $K$ prefix cells contain a jump of the inverse CDF, so the residue is correct except with probability at most $K2^{-b}$. Lift that residue to the integer $\widehat H$ nearest $C$ with any fixed tie rule. On joint success $|C-H|\le5mE/4<K/2$, so $\widehat H=H$. Add $(C-\widehat H)/m$ to $r$, clipping the increment to $[-E,E]$ first, and project the result onto $I$. Both operations preserve the claimed accuracy. Since $mE\le DT+E$, the bit count has the stated order.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:main}]
Consider dyadic cubes at levels $j=0,\ldots,J$. At level $j$ use the procedure of Lemma~\ref{lem:anchor} at every center in parallel, with
\[
 E_j=C_0 2^{-js},\qquad T_j=A(J-j+1),
\]
and the parent's output as anchor. The root starts at $1/2$. Taking $C_0\ge 2L_0+1$ suffices. A successful parent has error at most $E_{j-1}/4\le E_j/2$ and moving to the child changes the target by at most $L_0 2^{-js}$. Thus the premise propagates. All sites use fresh chunks. Locations, numbers of comparisons and all bit counts are fixed in advance.

For a fixed test point consider only the path to its leaf. If all operations succeed, the error of the piecewise constant estimate is $O(E_J)$. If level $j$ is the first failure, total movement after the last good anchor is at most $\sum_{h=j}^J E_h=O_s(E_j)$, including any later failures. The target moves by $O(E_j)$ as well. With $A>2s\log 2$ and $A\ge1$, squared risk is bounded by
\[
       C E_J^2+C\sum_{j=0}^J E_j^2 e^{-A(J-j+1)}
        =O(2^{-2Js}).
\]
No simultaneous success over the grid is required. The query and bit costs sum to
\[
 \sum_{j=0}^J O\!\left(2^{j(d+s)}(J-j+1)\right)=O(2^{J(d+s)}),\quad
 \sum_{j=0}^J O\!\left(2^{jd}(J-j+1)\right)=O(2^{Jd}).
\]
Choose $2^{Jd}$ comparable to a sufficiently small constant times $\min(k_1,B)$ if this improves on the ordinary estimator, using that estimator otherwise. Finite small budgets are absorbed in constants. This completes all upper bounds.
\end{proof}

\smallhead{Interpretation.}
The child count has a stochastic component of order $\sqrt m$. After subtracting the count at the parent estimate, its fluctuation is only of order $\sqrt{mE}$. The observed answer count supplies the coarse part of the random count for free. This is why sharing information about a residue can suffice even when the entropy of the full count grows. Simply resampling existing labels with new randomness cannot implement the coupling. Such postprocessing would be a randomized estimator of the original file.

\subsection{Higher smoothness by polynomial corrections}
\begin{corollary}\label{cor:smooth}
For fixed $s>1$ put $l=\lceil s\rceil-1$, $\alpha=s-l$. Require $p$ to take values in $I$, all partial derivatives of orders $1$ through $l$ to be continuous and bounded by $L_0$, and those of order $l$ to have $\alpha$-H\"older seminorm at most $L_0$ in sup distance. Then Theorem~\ref{th:main} holds with this $s$.
\end{corollary}
\begin{proof}
In the lower bounds use smooth compactly supported bumps in the open unit cube equal to one on a smaller cube. Rescale into each cell by $q$ and multiply by $\gamma q^{-s}$. Every derivative of order $j\le l$ has norm at most $C\gamma q^{j-s}$. The top derivatives have $\alpha$-H\"older seminorm $O(\gamma)$ by scaling, including across faces by vanishing on the boundary. The same information and testing comparisons apply.

In each dyadic cube $C$ at level $j$, use the affine image of a tensor grid with $l+1$ fixed distinct nodes per axis. The tensor interpolation operator $\mathcal I_C$ reproduces coordinatewise degree at most $l$ and has a finite, scale-independent sup norm $H$ by the Lagrange basis. Taylor approximation and reproduction give
$\|\mathcal I_C p-p\|_{\infty,C}\le A_0 2^{-js}$, also on boundary cells. Nodewise mean squared error bounds transfer to the interpolated function up to a constant by bounding the maximum squared error by the sum. Thus the no-bit and static constructions work by splitting each cell's comparisons and bits among its fixed number of nodes, reducing the number of cells by a constant factor when necessary.

For feedback keep a polynomial $P$ from the parent, starting with $1/2$. Write $E_j=C_0 2^{-js}$. At a node $x$ use the anchor $\clip_I P(x)$ and the count correction with tolerance $\eta E_j$ in place of $E_j/4$. For each fixed $0<\eta<1/4$ the same proof works by increasing $D$ so Bernstein's deviation is at most $\eta m E_j$. If the reported result is $u_x$, update the whole child polynomial by
\[
 P_{\rm child}=P+\mathcal I_C\!\left[
       \clip_{[-2E_j,2E_j]}(u_x-P(x))\right].
\]
Choose $C_0\ge1$ and $\eta$ so $A_0/C_0+H\eta\le2^{-s}$. If $\|P-p\|_{\infty,C}\le E_j$ and all node estimates succeed, no increment clips, and reproduction gives $P_{\rm child}=\mathcal I_C[u_x]$. Its error is at most $E_{j+1}$. Even after a failure the change is bounded by $2HE_j$ on the entire child. This avoids repeated amplification by signed interpolation weights. At a fixed test point the first failed cell at level $j$ therefore leaves error $O(E_j)$ after all later updates, and its probability is at most $3(l+1)^d e^{-T_j}$. Use the same geometric sums as above, with final projection to $I$. Costs change only by constants. No extrapolation beyond a parent cell is needed.
\end{proof}

\smallhead{Endpoints.}
For a fixed $0<a\le1/4$, on $[a,1-a]$ one has
$2(p-q)^2\le\kl(p\Vert q)\le(p-q)^2/[a(1-a)]$ by Pinsker and the chi-square bound. Two iid labels differ with probability at least $2a(1-a)$. Hence a packet of $\ell$ pairs fails to contain any unequal labels with probability at most $e^{-2a(1-a)\ell}$. Taking $\ell\ge 2\log(n)/[2a(1-a)]$ suffices for this term to be at most $n^{-2}$ in the private construction. The binomial atom estimate in the public shift likewise costs a factor of order $[a(1-a)]^{-1/2}$. These estimates are not uniform as $a$ vanishes.

\section{A scalar experiment and a fixed sketch}\label{sec:static}
With a uniform prior on $I$, the ordinary count is sufficient for the label vector. Its entropy is at most $\log(n+1)$, whereas conditional entropy is at least $\frac12\log(n+1)-C$ by the binomial maximum atom bound. The latter follows immediately from Stirling at a mode, uniformly on $I$. Thus
\[
  I(p;Y^n,S)\le \tfrac12\log(n+1)+C+b\log 2 .
\]
For any estimate the differential entropy of $p$ given the observation is at most $\tfrac12\log(2\pi e\,\E(\widehat p-p)^2)$, by translation, conditioning and Gaussian maximal entropy. This proves the $4^{-b}/n$ lower bound. Lemma~\ref{lem:floor} supplies the floor. The stronger static lower bound follows from Theorem~\ref{th:round} at $t=1$.

\subsection{A fixed-length code for random order statistics}
We give the scalar upper bound used in the regression construction. The sketch describes selected order statistics as deviations from their usual positions. Coding increments keeps its size proportional to the number of recorded ranks, even for very large $n$.

Take $M=\lfloor c\min(b,n)\rfloor$ for a sufficiently small absolute $c$, using the mean alone if $M<2$. Set $k=\lceil n/M\rceil$, $J=\lfloor n/k\rfloor$, $L_*=\sqrt{nM}$ and $U_{(0)}=0$. Under iid uniforms define
\[
  z_i=\operatorname{round}\big[L_*(U_{(ik)}-ik/n)\big],\quad
  1\le i\le J,\qquad z_0=0 .
\]
If $\sum_{i=1}^J|z_i-z_{i-1}|>C M$, replace the vector by zero. The number of possible codes is at most $2^J\binom{\lfloor CM\rfloor+J}{J}\le e^{C'M}$ by counting nonnegative increments in absolute value and their signs.

\smallhead{Truncation probability.}
Represent the $n+1$ uniform spacings by independent unit exponentials divided by their sum $T$. This follows by changing variables to the sum and proportions, whose density is constant on the simplex in the proportion variables. The successive full sums $B_i$ of $k$ exponentials are independent. Their centered moment generating functions give
$\E\exp(|B_i-k|/(2\sqrt k))\le C$ uniformly over $k$ by using both signs in $(1-u)^{-k}e^{-uk}$. Except with probability $O(e^{-c'M})$ we have
\[
  \sum_i|B_i-k|\le C M\sqrt{k},\qquad T\ge n/2,\qquad
   |T-n|\le C\sqrt{nM}
\]
by exponential Markov and gamma tail bounds. The sum of absolute code increments is then at most
\[
      J+\frac{L_*}{T}\left(\sum_i|B_i-k|+|n-T|\right)=O(M),
\]
using $Jk\le n$. This proves the truncation bound for a large fixed cutoff.

\smallhead{Using fair bits.}
A nonuniform code is not itself a preassigned string of fair bits. Round the code probabilities to multiples of $2^{-b}$ by flooring, then distributing the residual units among the largest fractional parts. The rounded law is the image of $S$ and differs in total variation by at most $e^{C'M}2^{-b}$. Couple the decoded and true truncated codes maximally and sample the uniforms conditionally on the true code. This order of simulation gives exactly the required joint law. With $c$ small the combined probability of a mismatch or truncation is $O(e^{-c'M})$, adjusting constants.

\smallhead{Estimation.}
Given $s_0$ successes let $j=k\lfloor s_0/k\rfloor$. With the decoded vector estimate by $s_0/n+z_{j/k}/L_*$ and project. Before rounding or truncation this equals $U_{(j)}+(s_0-j)/n$. For $j>0$, given $s_0$, the order statistic is distributed as $p$ times a $\operatorname{Beta}(j,s_0+1-j)$ variable. For $s_0\ge n/8$ the conditional variance is $O(k/n^2)$. Its estimator's conditional bias is
\[
 (s_0-j)\left(\frac1n-\frac{p}{s_0+1}\right)-\frac{p}{s_0+1},
\]
which also holds for $j=0$ with variance zero. Integrate using $\E(s_0-np)^2\le n/4$ and bound the event $s_0<n/8$ exponentially. This gives squared risk $O(k/n^2)$. Rounding adds at most a constant times $1/L_*^2$ in the squared bound. On a failure the squared correction is always $O(M/n)$ by the cutoff. Since $\E(s_0/n-p)^4=O(n^{-2})$, Cauchy--Schwarz bounds the exceptional contribution by $O(1/(nM))$. This proves the scalar static upper bound. The simulation by a conditional codebook is an existence argument, with no claim of efficient lookup.

\section{Why public feedback needs rounds}\label{sec:round}
A direct posterior density bound is awkward. Conditioning on a seed can create a sharply oscillating posterior. We instead build a nearby experiment whose history is constant in law on progressively finer parameter cells. Total variation is charged before conditioning on any rare history.

\begin{proof}[Proof of Theorem~\ref{th:round}]
Give $p$ the uniform prior on $I$. At depth zero the interval has width $w_0=1/2$. Inductively the approximate experiment has a history kernel constant on each cell of a deterministic partition of width $w_{i-1}$. Conditional on a history and the current cell, $p$ is therefore uniform in that cell. Use the true next-block kernel at this history. Changing the earlier history law costs no additional total variation, by contraction for the joint state including $p$. This step uses public memory. The private uniforms of past blocks cannot enter that kernel.

Set $h=t-i$, $\epsilon_i=c_0 2^{-h/4}$ with small positive $c_0$, and
\[
  A_i=\left\lceil (1+b)/\epsilon_i^2\right\rceil,\quad
  a_i=w_{i-1}/A_i,\qquad
  \ell_i=\left\lceil\sqrt{n a_i}/\epsilon_i\right\rceil .
\]
Divide the parent into $A_i$ equal bins. Temporarily expose memberships and the within-bin rank permutations for the thresholds in the current block. Given the parent and history the fresh coupling is fixed. Lemma~\ref{lem:split} permits resampling the chunk conditional only on this temporary information at cost at most $\epsilon_i$. We use the total budget $b$ as an upper bound at each step.

In the modified law only one count depends on $p$ inside its bin. For $M$ thresholds there, it has law $\Bin(M,u)$ with $u$ the normalized position in the bin. All successful indices follow from ranks. Subdivide each bin into $\ell_i$ equal cells and evaluate the count law at the midpoint of the finer cell. The averaged total variation cost is at most
\[
  \frac1{\ell_i}\int_0^1\frac{\sqrt M}{2\sqrt{u(1-u)}}\,du
  =\frac{\pi\sqrt M}{2\ell_i}.
\]
Indeed the total variation speed of a differentiable discrete family is bounded by half the square root of Fisher information by Cauchy--Schwarz on the score. Integrate along each path to its midpoint and each derivative is charged over length at most $1/\ell_i$. Endpoints follow by continuity. Since $\E M\le n a_i$, the mean cost is at most $\pi\epsilon_i/2$. Discard the temporary variables. The new joint history kernel is constant on cells of width $w_i=a_i/\ell_i$.

By induction the total variation between true and approximate joint laws of parameter and history is at most $\sum_i(1+\pi/2)\epsilon_i\le1/8$ for suitable $c_0$. If a true kernel is specified only almost surely, use any valid fixed coupling on unreachable public histories. In the final approximate experiment, even revealing the terminal cell leaves the parameter uniform there. Any estimator thus has probability at least $1/2-1/8$ of error at least $w_t/4$ in the true experiment.

It remains to keep constants uniform in $t$. Set $x_i=nw_i$, $F=1+b$ and $z_i=(n/2)^{2^{-i}}/F^{1-2^{-i}}$. Whenever $x_{i-1}\ge A_i$, rounding the two ceilings gives
\[
   x_i\ge \sqrt{x_{i-1}/(D F 2^h)},\qquad A_i\le D F 2^{h/2}
\]
for a universal $D\ge1$. If $z_t<4D$, Lemma~\ref{lem:floor} already proves the desired order. Otherwise $z_{i-1}=Fz_i^2$ and $z_i\ge(4D)^{2^h}$. Starting with $x_0=z_0$, induction gives $x_i\ge z_i/(2D\,2^h)$. Indeed the previous bound gives $x_{i-1}\ge F z_i^2/(4D\,2^h)\ge A_i$, and substitution proves the next bound. Thus $w_t\ge z_t/(2Dn)$, proving the claim after squaring. Taking logarithms yields the necessary round count.
\end{proof}

\smallhead{What each block buys.}
After localization to width $w$, even giving away a coarse bin leads to a count with typical fluctuation on the scale $\sqrt{nw/A}$. Here $A$ measures how many potential bins the coupling must cover. The proof applies this observation without presuming the true posterior has a smooth density or a single mode.

\section{Attaining the scalar information bound}\label{sec:sharp}
The local count correction already shows why feedback helps. Achieving the sharp scalar bit count needs a nearly lossless use of each successive alphabet. A constant factor lost per stage would accumulate. We describe a continuous random shift, built from two auxiliary groups of ordinary comparisons, that handles nonuniform code probabilities exactly.

\subsection{An internal random shift}
\begin{proposition}[A shift from independent auxiliary counts]
Conditional on any public history, the construction below produces exactly fair bits and a shift estimate from labels alone. For $m$ comparisons per group the circular error for a prescribed function of the first anchor count is at most
\[
 (2K)^{-1}+C(m^{-1/2}+\sqrt{|p-r|T}+T/\sqrt m)
\]
except on an event of probability at most $6e^{-T}$, for $T\ge1$, a fixed anchor $r\in I$ and dyadic alphabet size $K$.
\end{proposition}
\begin{proof}
At a common anchor $r\in I$ use one block of three groups of $m$ thresholds each. In group $j=0,1,2$ let $H_j$ be the count below $r$ and $C_j$ the count below $p$. The service can compute $H_j$ before the comparisons. The learner knows $C_j$. For the moment describe the joint law starting with product uniforms. Write $G$ for the CDF of $W=H_1-H_2$ and $a_w=G(w)-G(w-1)$. With independent private uniform $V$ set
\[
 D=G(W-1)+Va_W,\qquad
 \widehat D=G(C_1-C_2-1)+a_{C_1-C_2}/2 .
\]
Then $D$ is uniform and independent of $H_0$. The maximum atom is $O(m^{-1/2})$ by conditioning on one count and bounding the binomial mode. If
\begin{equation}\label{eq:good}
   |C_j-H_j-m(p-r)|\le m d_*,\qquad j=0,1,2,
\end{equation}
then $|D-\widehat D|\le C(1+2m d_*)/\sqrt m$. The unknown shift $m(p-r)$ cancels between groups. For $T\ge1$ condition \eqref{eq:good} fails with probability at most $6e^{-T}$ for
\[
       d_*=c_*(\sqrt{|p-r|T/m}+T/m)
\]
or any larger bound, by the signed binomial law and Bernstein's inequality. Take $c_*\ge1$ sufficiently large.

For any function $f(H_0)$ fixed by public history and any dyadic alphabet size $K$, define the chunk
\[
       S_*=\left\lfloor K\{D+f(H_0)\}\right\rfloor ,
\]
where braces mean fractional part. It is exactly uniform. The midpoint of its cell minus $\widehat D$ recovers $f(H_0)$ modulo one to circular error at most $1/(2K)+|D-\widehat D|$.

\smallhead{Forward implementation.}
For a preassigned chunk, sample $H_0$ according to its binomial law. Draw a uniform point in the chunk's interval, subtract $f(H_0)$ modulo one to obtain $D$, invert $G$ there, then sample $(H_1,H_2)$ conditional on the indicated difference. Within each group draw uniforms conditional on its count as in Lemma~\ref{lem:anchor}. Averaging over the fresh chunk restores the full product law. The private shift never has to be transmitted.
\end{proof}
Only the service has the exact continuous shift. The learner reconstructs an approximation. The summable inflation in the radius argument below gives bounded total overhead in bits up to multiplicative risk constants.

\subsection{Initialization without a tail penalty}
Write $\Pi$ for projection onto $I$. Use $m=\lfloor n/8\rfloor$ pilot comparisons for the projected empirical mean $r$, then three groups of $m$ for the first feedback block. Let $K$ be the largest power of two at most $\min(2^b,n^{1/4}/\log n)$. We give the proof for sufficiently large $n$ throughout. Smaller $n$ are covered by enlarging universal constants. If $K<16$ use the pilot alone. Otherwise set
\[
 X=(H_0-mr)/\sqrt m,\quad F(x)=\tfrac12+\arctan(x)/(2\pi),\qquad f(H_0)=F(X).
\]
Recover the circular estimate in $[0,1)$, project to $[F(-R),F(R)]$ for $R=K^{1/4}$, then invert $F$ to get $\widehat X$. Put
\[
 \alpha=1+\widehat X^2,\quad E_1=\frac{c_{\rm init}}{K\sqrt m},\qquad
 r_1=\Pi\left(r+\frac{C_0-mr-\sqrt m\,\widehat X}{m}\right).
\]

Except with probability $O(n^{-6})$ the pilot has error $O(\sqrt{\log n/n})$ and \eqref{eq:good} holds with $d_*=O(n^{-3/4}(\log n)^{3/4})$, by Hoeffding and conditional Bernstein at $T=8\log n$. Thus the shift error and $\sqrt m d_*$ are $o(1/K)$. On this event and for $|X|\le R$, projection gives ordinary error at most $1/K$ in $F$, since its range lies inside $(1/4,3/4)$. Inverse differentiation gives $|\widehat X-X|\le 2\pi(1+R^2)/K=O(1)$. Applying it again between the actual arguments gives
\[
 |\widehat X-X|\le C\alpha/K,\qquad
 \alpha\le C(1+X^2),\qquad |r_1-p|\le\alpha E_1
\]
for sufficiently large $c_{\rm init}$. Uniformly $\E\alpha^2=O(1)$. Indeed $X$ has a uniform sub-Gaussian tail and $\alpha\le 1+\sqrt K$ always, so exceptions contribute $O(K(n^{-6}+e^{-2\sqrt K}))$.

If $K=2^b$, stop. On $|X|>R$ under the concentration event the absolute error is at most $d_*+(|X|+R)/\sqrt m$. The tail gives $\E[(|X|+R)^2\ind_{\{|X|>R\}}]=O(K^{-2})$. Thus risk is $O(1/(nK^2))$. If more bits remain, $K\asymp n^{1/4}/\log n$, and the initial guarantee fails with probability $O(n^{-6})$. Keep the same observed $\alpha$ henceforth. Even at its cap, $\sqrt n\,\alpha E_1=O(K^{-1/2})=o(1)$.

\subsection{Refining almost one bit per bit}
Let $L=\lceil\log_2\log n\rceil$, $R_i=2^{L-i}$ and, for $2\le i\le L$, take
\[
 m_i=\lfloor n/(16 R_i)\rfloor,\quad T_i=A R_i,\qquad
 \eta_i=1/(8 R_i).
\]
Here $A\ge1$ is a sufficiently large fixed constant. The three-group costs after initialization sum to at most $3n/8$. Unused comparisons can be independent and ignored. At step $i$ write $m=m_i,E=E_{i-1},r=r_{i-1},\eta=\eta_i$. Plan
\[
       \delta=c_*(\sqrt{E T_i/m}+T_i/m),\qquad
       y=\eta E/(4\delta).
\]
Take the largest power of two at most $y$, allowing negative exponents in this planning step. If it is below $16/\eta$, skip this step, keeping the anchor and radius. Otherwise use this power as $K_i$. If it exceeds the remaining alphabet, use exactly that remaining alphabet as $K_i$, replace $\eta$ by $1$ and make this the final step. If this leaves fewer than 16 symbols, stop before the step, wasting at most three bits. Every executed stage satisfies
\[
       K_i\ge16/\eta,\quad K_i\le\eta E/(4\delta),\quad 0<\eta\le1 .
\]
These decisions are deterministic, independent of $\alpha$ and observations.

Use the shift with $P=2m\alpha E(1+\eta/2)$ and $f(H_0)=(H_0-mr)/P$. Of the real lifts of its decoded circular estimate choose the nearest to $(C_0-mr)/P$, denoted by $\widehat f$. Set
\[
 E_i=(1+\eta)E/K_i,\qquad
 r_i=\Pi\left(r+\clip_{[-\alpha E,\alpha E]}
                   ((C_0-mr-P\widehat f)/m)\right).
\]
Given $|p-r|\le\alpha E$, condition \eqref{eq:good} holds with $d_*=\alpha\delta$ except with probability $6e^{-T_i}$. The shift error is bounded by $C'\sqrt m\,\alpha\delta$ since $m\delta\ge1$. Some lift therefore gives error in the raw increment relative to $p-r$ at most
\[
 \alpha\left[(1+\eta/2)E/K_i+\delta(1+3C'\sqrt m\,\alpha E)\right]\le\alpha E_i .
\]
Here $\sqrt m\,\alpha E\le\sqrt n\,\alpha E_1=o(1)$ and $2\delta\le\eta E/(2K_i)$. That lift is uniquely nearest since its absolute increment is at most $\alpha(E+E_i)<P/(2m)$ by $K_i\ge16/\eta$. The slack is important. Clipping and projection preserve the guarantee.

\subsection{Accounting for every failure}
For an uncapped stage, executed or skipped, $E_i\le C\delta/\eta_i^2$. For a skip use $y<32/\eta_i$, otherwise $K_i>y/2$. Writing $x_i=nE_i$ gives
\[
 \max(1,x_i)\le C A R_i^4\sqrt{\max(1,x_{i-1})}.
\]
Iterating in logs, the initial contribution is at most $2^{1-i}\log n\le2R_i$. Earlier stages contribute at most
$\sum_{j\ge0}2^{-j}[\log(CA)+4\log R_i+4j\log 2]$.
Hence $\log\max(1,x_i)\le C''(1+\log A)R_i$ through every uncapped stage, including initialization. Completing the schedule without a cap gives $E_L=O(1/n)$.

On the other hand, $\prod(1+\eta)$ over executed stages is bounded by a universal constant, since $\sum_i\eta_i\le1/4$ apart from a possible terminal replacement. Multiplying the radius recursions shows that on exhaustion of the bits the final radius is at most $C/(\sqrt n\,2^b)$, including a factor of eight for possibly wasted bits. This gives the required risk on success since $\E\alpha^2=O(1)$.

If the first unsuccessful refinement is $i$, subsequent clipping bounds the final error by $3\alpha E_{i-1}$ since active radii shrink at least eightfold. Conditional on the successful prefix, failure probability is at most $6e^{-A R_i}$, including a capped step. The scale $\alpha$ is already measurable. Summing these contributions costs at most
\[
 \frac{C\E\alpha^2}{n^2}\sum_{i=2}^L
      \exp\{[4C''(1+\log A)-A]R_i\}=O(n^{-2})
\]
for sufficiently large fixed $A$. Initial failures in this regime contribute $O(n^{-6})$. This proves the public feedback part of Theorem~\ref{th:scalar}.

\section{Two rounds if the simulator remembers}\label{sec:private}
Here the service can keep the private pilot thresholds. A direct construction illustrates how sensitive the rounds result is to this one assumption. It uses only comparisons and fair relative orders of independent pairs. Those orders can carry information about a private estimate. This is a boundary case for interpreting any improvement as variance reduction.

\begin{proof}[Private memory part of Theorem~\ref{th:scalar}]
For large $n$ let $b'=\min\{b-3,\lceil\frac12\log_2 n\rceil\}$ and $M=2^{b'}$. Use the ordinary mean for $b<4$. Reserve $2b'+3$ groups of $\ell=\lceil 2.5\log n\rceil$ pairs each for block two. The pilot takes the remaining $m=n-2\ell(2b'+3)\ge n/2$ iid comparisons. Its public average is $r$. The private bracket $[a,c]$ between the largest successful threshold and smallest failure uses defaults 0 and 1. Write $v=(a+c)/2$, $Z=\sqrt m(v-r)$. Each gap to $p$ has tail at distance $u$ bounded by $e^{-mu}$. Hence $\E(c-a)^2=O(m^{-2})$ and $Z$ has a uniform sub-Gaussian tail by Hoeffding, since $\sqrt m\,u\le\sqrt m$ for $0\le u\le1$.

Quantize $F(Z)=1/(1+e^{-3Z})$ into $M$ equal bins and reconstruct using the inverse at the bin midpoint, giving $Z_*$. Then
\begin{equation}\label{eq:comp}
       |Z_*|\le C\log(2M),\qquad \E(Z_*-Z)^2\le C/M^2 .
\end{equation}
Indeed on $|Z|\le(\log M)/6$ the distance of $F(Z)$ to an endpoint is at least $(1+\sqrt M)^{-1}$. Intermediate inverse derivatives are bounded by $C e^{3|Z|}$ there, with bounded second moment. On the complement use the first bound and the sub-Gaussian tail, enlarging constants for bounded $M$.

\smallhead{Making the index readable.}
Generate the block-two pairs of iid uniforms as unordered values first. In a group designate the first pair whose smaller value is below $c$ and larger value at least $a$. If there is no such pair designate the first position by default. Call the group good if the designated pair spans the entire bracket. In a good group its position is the first pair giving unequal answers, for any compatible $p$ almost surely. The learner can then read its orientation from the ordered answers.

There are two packets of $b'$ groups apiece, with three other groups as flags. Choose the first packet if every group in it is good and the second otherwise. For each chosen group set the orientation of its designated pair to the corresponding index bit added modulo two to a distinct fresh seed bit. Set the three flag orientations to the packet choice, each added modulo two to its own fresh bit. All other orientations are independent fair private bits. Conditional on pilot data and unordered values, the selected positions and index are fixed before these fresh bits. Averaging the bits leaves \emph{all} orientations independent and fair. The second block therefore has the required full conditional product law. No current comparison was used to generate its thresholds.

In each group the learner reads the first unequal pair, using a fixed default if none. Undoing the three flag bits and taking a majority selects the packet. Undo its $b'$ seed bits to read the index. Conditional on the pilot, a group is bad with probability at most
\[
        q=2\ell(c-a)+(5/8)^\ell .
\]
Indeed a threshold may land inside the bracket, or no pair may straddle $p$ since $p^2+(1-p)^2\le5/8$. Different groups' goodness events are independent given the pilot. A wrong index requires two bad flags or a bad group in each packet. The probability is at most $(3+(b')^2)\E q^2=O((\log n)^4/n^2)$.

Return $r$ plus the decoded value divided by $\sqrt m$, projected onto $I$. With a correct index use \eqref{eq:comp} and the pilot bracket bound. Even a wrong index changes this estimate by at most $C\log(2M)/\sqrt m$. The total risk is
\[
        O\left(n^{-2}+\frac{1}{nM^2}+\frac{(\log n)^6}{n^3}\right)
          =O(n^{-2}+4^{-b}/n).
\]
This completes the theorem.
\end{proof}

The packet construction is unnecessary for the function rate. The public algorithm in Section~\ref{sec:reg} keeps no earlier thresholds, chooses all sampling locations in advance and uses only counts. The difference between the models is the persistent information at the service, despite their identical ordinary label laws.

\section{Experiments}\label{sec:exp}
The mathematical results optimize over sampling procedures. We test simpler finite versions, including cases where feedback loses. The simulations generate sufficient counts rather than individual answers. For a block at anchor $r$ we can draw $H\sim\Bin(m,r)$, then obtain the actual count by
\[
 C=\begin{cases}
 H+\Bin(m-H,(p-r)/(1-r)),&p\ge r,\\
 H-\Bin(H,(r-p)/r),&p<r .
 \end{cases}
\]
At coincident endpoints take $C=H$. This uses $p$ only to simulate the comparisons. Uniformly permuting positions gives the corresponding ordered law. Where a random prefix is needed, one can draw the count first and use a random point in its probability interval to generate the prefix, reversing the forward simulation with the same joint distribution. Every estimator is computed without hidden counts. We assume ideal sampling in the proofs and ordinary floating-point statistical routines for experiments. No runtime extrapolation to a deployed model is intended.

\subsection{A blind learner with the correct prior}
The key control is an estimator given exactly the same labels plus true nuisance parameters, with only the seed withheld. We want to separate information gains from differences in fitting ability.

For $J=4,\ldots,11$ use a one-dimensional binary tree with $2^j$ equally spaced cell centers at level $j$. Set $t=J-j+1$, $h=\lceil\log_2 t\rceil$. Each site uses $m=4\cdot 2^{j+h}$ trials, modulus $K=32\cdot 2^h$ and $6+h+2t$ fresh bits. Start at $1/2$, decode the residue as in Lemma~\ref{lem:anchor}, and clip each increment to $\pm 2^{1-j}$ before projecting onto $I$. Ties are resolved by taking the increment in $[-K/2,K/2)$ in count units. Modulo probabilities are evaluated by discrete Fourier inversion of the binomial generating polynomial. Parent estimates are on a lattice, so these tables can be reused. This schedule uses the same mechanism as the proof with explicit experimental constants. It is not asserted to satisfy the conservative tail constants used there.

Draw a background with level $a$ uniform on $[.46,.54]$ and phase $\phi$ uniform on $[0,1)$. Write $T(x)=|\{x+\phi\}-1/2|-1/4$. In the main trial
\[
 p(x)=a+.32 T(x)+\frac{.64}{D}\theta_{\lfloor Dx\rfloor}
           (1/2-|\{Dx\}-1/2|),\qquad 0\le x<1,
\]
with the continuous value at one. The $D$ signs are independent fair coins. We took $D=2^{\operatorname{round}((2J+2.89)/3)}$, of order $N^{1/3}$. These functions are Lipschitz with constant at most $.96$. Use 96 trials per size and evaluate squared error at 8,192 fixed midpoints. The finite grid is a quadrature convention. The shape and schedule were developed in an exploratory simulation. None of these experiments certifies the minimax powers.

\smallhead{Bayes control.}
Give the blind learner $a,\phi,D$, both coefficients, sign prior and all node counts. Because the labels are jointly independent given the target, their binomial likelihoods for each sign multiply across sites. For a site with success count $C$ and candidate probabilities $p_+,p_-$ the log likelihood ratio is
\[
       C\log(p_+/p_-)+(m-C)\log((1-p_+)/(1-p_-)).
\]
Sum within each sign's support to get $\lambda$. Replace that sign by $\tanh(\lambda/2)$ in the exact formula for $p$. This is the posterior mean, hence optimal for squared risk with this extra information. The feedback estimator receives none of the background parameters or the bump model. The estimated Bayes risk is a lower bound in expectation on the risk of any labels-only learner for this prior and design. A Monte Carlo average of that risk has sampling error.
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, font=\small]
\node[below,graytext] at (0,0) {$10^3$};
\node[below,graytext] at (2.33,0) {$10^4$};
\node[below,graytext] at (4.66,0) {$10^5$};
\node[below,graytext] at (6.99,0) {$10^6$};
\node[below,graytext] at (9.32,0) {$10^7$};
\draw[graytext!17] (0,1.08) -- (10.85,1.08);\node[left,graytext] at (0,1.08) {$10^{-8}$};
\draw[graytext!17] (0,2.16) -- (10.85,2.16);\node[left,graytext] at (0,2.16) {$10^{-7}$};
\draw[graytext!17] (0,3.24) -- (10.85,3.24);\node[left,graytext] at (0,3.24) {$10^{-6}$};
\draw[graytext!17] (0,4.32) -- (10.85,4.32);\node[left,graytext] at (0,4.32) {$10^{-5}$};
\draw[graytext!17] (0,5.4) -- (10.85,5.4);\node[left,graytext] at (0,5.4) {$10^{-4}$};
\draw[graytext!17] (0,6.48) -- (10.85,6.48);\node[left,graytext] at (0,6.48) {$10^{-3}$};
\draw[draw=graytext,dashed,line width=1.05pt] (0.643,6.529) -- (2.05,6.175) -- (3.454,5.733) -- (4.857,5.256) -- (6.26,4.88) -- (7.663,4.421) -- (9.066,3.955) -- (10.468,3.567);
\fill[graytext] (0.643,6.529) circle (1.45pt);
\fill[graytext] (2.05,6.175) circle (1.45pt);
\fill[graytext] (3.454,5.733) circle (1.45pt);
\fill[graytext] (4.857,5.256) circle (1.45pt);
\fill[graytext] (6.26,4.88) circle (1.45pt);
\fill[graytext] (7.663,4.421) circle (1.45pt);
\fill[graytext] (9.066,3.955) circle (1.45pt);
\fill[graytext] (10.468,3.567) circle (1.45pt);
\node[anchor=west,text=graytext,font=\footnotesize] at (10.468,3.567) {Ordinary histogram};
\draw[draw=clay,solid,line width=1.05pt] (0.643,5.476) -- (2.05,5.394) -- (3.454,4.819) -- (4.857,4.199) -- (6.26,4.112) -- (7.663,3.519) -- (9.066,2.902) -- (10.468,2.823);
\fill[clay] (0.643,5.476) circle (1.45pt);
\fill[clay] (2.05,5.394) circle (1.45pt);
\fill[clay] (3.454,4.819) circle (1.45pt);
\fill[clay] (4.857,4.199) circle (1.45pt);
\fill[clay] (6.26,4.112) circle (1.45pt);
\fill[clay] (7.663,3.519) circle (1.45pt);
\fill[clay] (9.066,2.902) circle (1.45pt);
\fill[clay] (10.468,2.823) circle (1.45pt);
\node[anchor=west,text=clay,font=\footnotesize] at (10.468,2.823) {Bayes, no bits};
\draw[draw=pine,solid,line width=1.05pt] (0.643,6.207) -- (2.05,5.561) -- (3.454,4.902) -- (4.857,4.274) -- (6.26,3.622) -- (7.663,2.959) -- (9.066,2.306) -- (10.468,1.647);
\fill[pine] (0.643,6.207) circle (1.45pt);
\fill[pine] (2.05,5.561) circle (1.45pt);
\fill[pine] (3.454,4.902) circle (1.45pt);
\fill[pine] (4.857,4.274) circle (1.45pt);
\fill[pine] (6.26,3.622) circle (1.45pt);
\fill[pine] (7.663,2.959) circle (1.45pt);
\fill[pine] (9.066,2.306) circle (1.45pt);
\fill[pine] (10.468,1.647) circle (1.45pt);
\node[anchor=west,text=pine,font=\footnotesize] at (10.468,1.647) {Public feedback};
\draw[draw=navy,dashed,line width=1.05pt] (0.643,5.347) -- (2.05,4.698) -- (3.454,4.049) -- (4.857,3.398) -- (6.26,2.744) -- (7.663,2.092) -- (9.066,1.43) -- (10.468,0.735);
\fill[navy] (0.643,5.347) circle (1.45pt);
\fill[navy] (2.05,4.698) circle (1.45pt);
\fill[navy] (3.454,4.049) circle (1.45pt);
\fill[navy] (4.857,3.398) circle (1.45pt);
\fill[navy] (6.26,2.744) circle (1.45pt);
\fill[navy] (7.663,2.092) circle (1.45pt);
\fill[navy] (9.066,1.43) circle (1.45pt);
\fill[navy] (10.468,0.735) circle (1.45pt);
\node[anchor=west,text=navy,font=\footnotesize] at (10.468,0.735) {Dependent grid};
\node[below,graytext] at (5.32,-.53) {Number of comparisons};
\node[rotate=90,text=graytext] at (-1.46,3.46) {Integrated squared error};
\end{tikzpicture}
\caption{Independent random signs on a known background family. Each point averages 96 trials. The Bayes decoder receives the true background and the identical label file. It wins at the four smallest budgets. The feedback estimator wins their comparison at the four largest. The dependent grid is outside the sampling constraint. Both axes are logarithmic. The number of unknown signs changes discretely across budgets.}
\label{fig:risk}
\end{figure}

\begin{table}[tbp]
\centering\small
\caption{Identical-label comparison on random signs. Entries are mean squared error times $10^6$. The last column counts trials with lower loss using feedback than using the blind Bayes estimator.}
\label{tab:reg}
\begin{tabular}{rrrrrrr}
\toprule
$N$ & $B$ & $D$ & Pooled & Bayes & Feedback & Wins \\
\midrule
1,888 & 323 & 16 & 1050 & 118 & 559 & 0 \\
7,584 & 667 & 16 & 468 & 98.8 & 141 & 20 \\
30,368 & 1,357 & 32 & 183 & 29.0 & 34.6 & 17 \\
121,504 & 2,739 & 64 & 68.7 & 7.73 & 9.07 & 19 \\
486,080 & 5,506 & 64 & 28.8 & 6.42 & 2.26 & 96 \\
1,944,384 & 11,042 & 128 & 11.7 & 1.81 & 0.549 & 96 \\
7,777,600 & 22,116 & 256 & 4.57 & 0.486 & 0.136 & 96 \\
31,110,464 & 44,266 & 256 & 1.86 & 0.411 & 0.0335 & 96 \\
\bottomrule
\end{tabular}
\end{table}

\smallhead{Results and controls.}
The pooled estimator uses all observations at or below a selected level, grouped by ancestor, with the best common level selected retrospectively on test risk. This favors the baseline. Table~\ref{tab:reg} and Figure~\ref{fig:risk} show a crossover. At $N=31{,}110{,}464$, $B=44{,}266$, measured risk with feedback was $(3.349\pm .011)\cdot10^{-8}$, versus $(4.114\pm .024)\cdot10^{-7}$ for the blind Bayes learner. The ratio of means is $12.28$. Errors here and below are one standard error over replicates. The Bayes advantage at small sizes and its uneven progress reflect the growing, discrete sign count. The paired comparison is within each size.

At the largest budget a fresh independent histogram scored $2.008\cdot10^{-6}$. A proxy given exact counts in equal probability-axis bins and even the bin containing the true probability scored $1.040\cdot10^{-7}$. This proxy uses $\max(1,\lfloor B/g\rfloor)$ bins per site for $g$ spatial cells. It is an assisted diagnostic, with no claim to be optimal or feasible at the bit budget. A full-threshold bracket gave $1.059\cdot10^{-8}$ and a randomly shifted, dependent grid gave $4.789\cdot10^{-9}$. These four controls use $\lfloor N/g\rfloor$ trials per site, with $g$ chosen retrospectively from powers of two through $\min(2^{J+2},8192)$. For the shifted grid the success count is $\lfloor mp+V\rfloor$ for uniform $V$. It violates independence. More permissive interfaces can be materially better.

A second family, $a+.8T(x)$, illustrates the role of structural knowledge. At the largest size the feedback tree scored $3.98\cdot10^{-8}$. A labels-only fit using the known triangle slope, the average and phase of the first Fourier coefficient scored $2.01\cdot10^{-8}$. A histogram alone would have missed that reversal.

\subsection{Scalar checks and rare failures}
For a simpler anchor implementation, take a prefix of the binomial quantile of $H$ itself, using the prefix midpoint at the decoder. For $n=65{,}536$ and uniform $p\in I$, a follow-up of 131,072 fresh trials per method gave the following results. The settings were selected after the first sweep. Static splits at $.5,.25,.75,.375,.625$ use $4,3,3,3,3$ bits and recursively split parent counts. Feedback uses an ordinary quarter-budget pilot followed by one or two equal correction blocks sharing the bits equally.
\begin{center}
\small
\begin{tabular}{lrrr}
\toprule
Procedure & Bits & MSE & SE of MSE\\
\midrule
Clipped mean &0&$3.506\cdot10^{-6}$&$1.375\cdot10^{-8}$\\
Five static splits &16&$4.252\cdot10^{-7}$&$2.079\cdot10^{-9}$\\
One correction &16&$6.031\cdot10^{-8}$&$3.187\cdot10^{-10}$\\
Two corrections &16&$1.846\cdot10^{-8}$&$5.956\cdot10^{-10}$\\
\bottomrule
\end{tabular}
\end{center}
These ratios concern particular implementations. The sharp scalar construction of Section~\ref{sec:sharp} is a mathematical upper bound. We checked its shift operation separately by summing over all ordered answer strings for group sizes two and three. Across 160 small cases the maximum absolute deviations from the prescribed seed and answer masses were each below $5\cdot10^{-16}$. In contrast the largest total variation distance of their joint law from the product of those two marginals was $.684$. A separately tested four-step heuristic mixes quantiles and modulo counts with sizes in ratio $1:4:16:64$ after a pilot. At $n=2^{24}$ and 32 bits, two wrong lifts among 131,072 trials accounted for $94.91\%$ of the squared error. Adding bits can worsen this heuristic by changing its schedule. The optimal risk is monotone since extra bits can be ignored. A small empirical variance on a run without such an event gives little assurance about tail loss.

For private memory we used 12,000 trials per budget at each of five probabilities, $.27$, $.351$, $.484$, $.57$ and $.68$. At $n=2^{12},2^{16},2^{20}$ and $b=3+\frac12\log_2 n$ the observed $n^2$ times MSE averaged $2.22,1.87,1.83$, respectively. A version without redundant packets had intermittent large errors. This comparison uses the private pilot bracket, which is forbidden in the public-history results.

\subsection{Transfer to held-out byte prediction}
We tested whether the effect survives a learned prediction rule on real text. The teacher is a smoothed suffix model with up to four preceding bytes and the known high bits of the current byte. A separate public text selects the 32,768 most frequent states, each given $n$ independent binary answers. The teacher was fit on five other mathematical texts. The student stores the estimated probability per retained state and a 13-coefficient logistic calibration model trained on two further documents. Features use smoothed logits of the estimate and public model, and interactions with public frequency. Every method receives its own calibration fit. Beyond the retained contexts, all use the same public predictor. The test covers all 4,600,201 bytes of five held-out mathematical-paper text exports, including the $37.84\%$ of bit positions outside the retained dictionary.

Each context has an independent public byte. Two stages use fractions $(1/4,3/4)$, bit allocation $(0,8)$ and blend weights $(.2,.8)$. Three use $(1/8,1/4,5/8)$, bits $(0,4,4)$ and weights $(.05,.15,.8)$. Each correction uses the last estimate as anchor and the midpoint of the binomial quantile prefix as above. Blind controls pool the \emph{identical} counts. The stronger probability-aware sampler uses the unknown $p$ directly in a binomial inverse CDF and so lies outside our comparison model.
\begin{table}[htbp]
\centering\small
\caption{Held-out log loss in bits per byte, averaged over ten seeds with texts fixed. The three numeric columns give comparisons per state for sampling methods. Direct messages and exact probabilities use other interfaces.}
\label{tab:text}
\begin{tabular}{lrrr}
\toprule
Signal for the student & 16 & 64 & 256\\
\midrule
Fresh iid empirical mean &2.62813 &2.57551 &2.55906\\
Static public model anchor &2.66412 &2.60165 &2.57430\\
Two stages, blind &2.62851 &2.57580 &2.55928\\
Two stages, blend &2.62358 &2.57121 &2.55723\\
Three stages, blind &2.62811 &2.57454 &2.55918\\
Three stages, final estimate only &2.64553 &2.57557 &2.55790\\
Three stages, blend &2.62562 &2.57025 &2.55694\\
\midrule
All thresholds visible &2.59678 &2.56359 &2.55545\\
Probability-aware coupling &2.59255 &2.56234 &2.55520\\
Dependent grid &2.57469 &2.55759 &2.55385\\
Direct 8-bit message &2.55378 &2.55378 &2.55378\\
Exact teacher &2.55255 &2.55255 &2.55255\\
\bottomrule
\end{tabular}
\end{table}

At 64 draws the three-stage blend lowered equal-state teacher MSE from $.000732$ to $.000344$ relative to its blind decoder. Its paired saving in log loss was $.004292\pm .000344$ bits per byte, about $0.17\%$. All ten paired runs and each document's average favored the blend. Two stages saved $.004582\pm .000227$. These errors describe variation across randomization seeds, not future text. The final estimate alone at three stages \emph{lost} to blind at $n=64$ despite reduced teacher MSE. Weighting and calibration matter.

At that budget the answers cost 256 KiB as raw bits, plus 32 KiB of shared randomness. A direct byte per state alone costs 32 KiB and gives lower loss. If counts are compressed instead, one count takes 7 bits per state and the three counts take 15 at fixed width. Equality of raw answer budgets does not ensure equality of coded storage or latency. Hard counts fit directly on teacher data achieved $2.55839$ bits per byte. A system allowed those alternatives should compare against them. The experiment is a small conditional prediction study, with no evidence of a large-model scaling advantage.

\subsection{What a recipient of the labels can test}
For a fixed state the count from a file of $n$ replies follows $\Bin(n,p)$ under the public design after averaging over the seed. The nonrandom central acceptance region between the 0.025 and 0.975 binomial quantiles, inclusive, has probability at least 0.95. Evaluating its exact binomial mass numerically over the 32,768 stored teacher probabilities gives minimum and mean acceptance of $(0.95054,0.98807)$ at 64 replies and $(0.95001,0.98401)$ at 256. This is marginal acceptance for a stated null, without any simultaneous guarantee across states. Randomizing within each cdf jump using an independent uniform gives exactly uniform null ranks. For an evenly spaced randomly shifted grid, take $p=1/2$ and even $n$. The count is always $n/2$, so the same central test accepts with probability one. A direct probability byte could accompany a valid iid file, but gives additional parameter information. It violates a different constraint.

\begin{center}
\includegraphics[width=.91\linewidth]{attribution.pdf}\\
\parbox{.96\linewidth}{\small\textbf{Contributions to the blind decoder's excess loss.} Each pair sums to the saving in bits per byte. Intervals show one standard error across ten seeds on fixed texts.}
\end{center}
At 64 draws the final estimate alone saves $0.002493$ on states in $I$ and loses $0.003520$ outside it, on the same total byte denominator. The blend saves $0.002982$ and $0.001310$ respectively. At 256 the blend's paired total saving is $0.002238\pm0.000115$. Of the retained contexts 28,577 have probabilities outside $I$. This exploratory partition uses the same fitted calibrators. It does not establish that endpoints caused the reversal. The private-pilot construction can carry an estimate by randomizing orientations while preserving the unconditional law, as in distribution-preserving communication~\cite{wang}. Marginal calibration gives no confidentiality guarantee and need not hold after conditioning on the full seed.

\section{Related work and limits}
\smallhead{Information about the noise.}
Blackwell's comparison of experiments \cite{blackwell} already makes the full observation decisive. A learner can ignore a seed. One cannot in general regenerate an informative seed given only the outcomes without knowing the parameter. If a parameter-independent postprocessing kernel could recover the richer transcript exactly, the two risks would coincide for every loss. Our separations give examples where this fails. Noise helpers in Gaussian modulation \cite{helper} directly study descriptions of channel noise. Randomized quantization with output constraints \cite{saldi}, communication-constrained inference with shared coins \cite{acharya}, and single-bit transmission of a real number \cite{ben} address overlapping resources. In our experiment the only target-dependent operation is the prescribed comparison. The side information must be realizable from preassigned fair bits together with private randomness. It may be dependent on the sample, and the unconditional joint law is fixed for each target.

\smallhead{Existing building blocks.}
Mayekar and collaborators \cite{wyner} already use nearest-representative modulo decoding and shared random threshold comparisons against side information. The residual count $C-H$ is a control variate using common random numbers. Adaptive simulation with control variates has a long history \cite{adaptive}. Correlated quantization \cite{corr} exploits dependencies across reports. Wang and Moulin \cite{wang} use distribution-preserving permutations for communication. We claim no new principle in the individual operations of subtracting a control, companding, choosing a representative, sharing a random shift or assigning orientations. The substantive question is their attainable rate when \emph{all} labels retain the original product law. In particular, the auxiliary difference in Section~\ref{sec:sharp} lets the learner approximate a shift which the simulator can make exactly uniform.

\smallhead{Fields, quantization and interaction.}
Randomized one-bit sensing of fields \cite{field}, interactive quantile estimation \cite{raj}, and adaptive localization of change points \cite{lan} all precede this problem. Active learning \cite{castro} can choose queries to refine a boundary. We fix spatial locations in advance, and within each block the unconditional vertical design remains uniform. Boundary estimation and nonregular regression \cite{meister,jirak} supply precedents for rates faster than ordinary smooth regression. Quantized minimax estimation and distributed nonparametric regression \cite{zhu,zhud} price information about the estimate or sample. Liu \cite{liu} proves an interaction advantage for pointwise density estimation with separately observed coordinates. In that experiment samples are unlimited and transmitted bits constrained. Here the learner always receives every comparison, the finite sample size and seed length both matter, and the seed marginal is parameter-free. Functional quantization of Gaussian processes \cite{lp} motivates the static sketch. The proof deals directly with the queried random rank and finite fair bits.

\smallhead{Teacher sampling.}
Sampled IDs in distillation \cite{sparse}, systematic teacher sampling and geometry-aware compression \cite{adaptivekd}, and quasi-Monte Carlo generation \cite{quasi} already challenge independent sampling as a default. They motivate the out-of-model controls in Table~\ref{tab:text}. For ordinary independent outputs with \emph{unrelated} seeds no such improvement is possible. Conversely a teacher free to transmit probabilities can bypass the comparison problem. The present advantage is specific to a cooperative service required to supply a reusable, exactly independent label file.

\section{Discussion}
A label law alone does not price a simulator as a source of supervision. One must specify the observed side information, its joint law with the comparison noise and which histories can change that law. In the function problem the same fair bits pay for local accuracy at many sites through inherited estimates. In the scalar problem, private retention changes the necessary depth even when the best unlimited-depth risks agree.

Three unresolved questions concern the frontier of the model. Can one achieve comparable bounds with a sampler whose running time, memory and finite-precision error are controlled? What happens for a multinomial distribution with no known smooth ordering of contexts? And is there a practical application where preserving iid samples is valuable enough to outweigh a separate, quantized probability channel? The byte study shows why the third question is consequential. It gives a gain at a fixed observation interface and a loss once that restriction is relaxed.

\smallhead{Reproducibility.}
The accompanying archive has source, prior-art notes, the numerical sufficient statistics for text replay, document provenance, all per-trial regression risks and the scalar audit including unsuccessful schedules. Text comes from the \href{https://github.com/openai/math/tree/a2bbc6fd79ca59f967fa6599169d1e688ca75185}{OpenAI mathematics archive}, a narrow domain with repeated formatting. Individual text documents are unnecessary for the numerical replay. Binary count simulations do not benchmark sampling speed.

\end{document}